\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Sharp rates for the individual residuals of averaged fixed point iterations},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\la}{\lambda}
\newcommand{\lm}{\lambda_{\max}}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\prox}{prox}

\begin{document}
\title[Individual residuals of averaged iterations]{Sharp rates for the individual residuals of averaged fixed point iterations}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the arguments, proofs, code and \LaTeX{} source under the contributor's supervision.
The first example with the exponent $1/4$, for two maps with equal weights, comes from an earlier unpublished note of the same project, prepared with OpenAI Codex.
Anthropic's Claude developed the general results, wrote the first proofs and programs, searched the literature and drafted the paper.
OpenAI Codex checked and revised the arguments, added the finite Gram matrix formula, strengthened the bounds for unequal weights and extended the Lean verification.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $T$ be a weighted average of finitely many nonexpansive maps $T_i$ of a Hilbert space with a common fixed point, and let $u_n$ be the Krasnosel'ski\u{\i}--Mann iterates of $T$.
    For a constant step strictly between zero and one, the residual of $T$ at $u_n$ is $O(n^{-1/2})$, giving $O(n^{-1/4})$ for the individual residuals $\|T_iu_n-u_n\|$.
    We show that the exponent $1/4$ is sharp for the worst starting point, already for two fixed linear isometries, namely the bilateral shift and the same shift with one sign changed.
    For linear isometries we obtain exact finite-dimensional optimization problems for the worst-case constants.
    If all weights are at most $1/2$, then the largest weighted variance of the vectors $T_iP(T)x$ over all linear isometries and unit vectors $x$ is the sum of the squares of the coefficients of the polynomial $P$.
    For each fixed starting point and constant step in $(0,1)$ the individual residuals are square summable, so the best iterate has the order $n^{-1/2}$.
    The Halpern iteration has the optimal order $n^{-1/2}$ among methods confined to the Krylov spaces of the average, for every fixed choice of positive weights.
    For averages of proximal maps of convex functions already the last iterate has the order $n^{-1/2}$, whereas the resolvents of monotone operators in general have the order $n^{-1/4}$.
\end{abstract}

\maketitle

\section{Introduction}

For norm inequalities on a complex Hilbert space we use the real part of its inner product.
Let $T_1,\dots,T_N$ be nonexpansive maps of a Hilbert space $H$ into itself, let $\la_1,\dots,\la_N>0$ be weights with the sum $1$, and assume that $N\ge2$.
To find a common fixed point of the maps $T_i$ one can iterate their average
$$
    T=\sum_{i=1}^N\la_iT_i .
$$
If a common fixed point exists, then every fixed point of $T$ is one.
For steps $\alpha_k\in[0,1]$ the Krasnosel'ski\u{\i}--Mann iteration is
\begin{equation}\label{eq:km}
    u_k=(1-\alpha_k)u_{k-1}+\alpha_kTu_{k-1}\qquad(k\ge1).
\end{equation}
In a network of $N$ agents this describes the simplest protocol, in which each agent replaces the common state $u_{k-1}$ by $(1-\alpha_k)u_{k-1}+\alpha_kT_iu_{k-1}$ and the new states are averaged.

The residual $\|u_n-Tu_n\|$ is well understood.
For a constant step in $(0,1)$ and a fixed point it is $O(n^{-1/2})$.
For arbitrary steps on bounded convex sets in normed spaces see Cominetti, Soto and Vaisman \cite{CoSoVa2014}.
Our aim is to make $u_n$ almost fixed by each $T_i$.
We measure this by
$$
    L(u)^2=\sum_{i=1}^N\la_i\|T_iu-u\|^2,\qquad V(u)=\sum_{i=1}^N\la_i\|T_iu-Tu\|^2 .
$$
In particular $\|T_i u-u\|\le L(u)/\sqrt{\la_i}$ for each $i$.
The number $V(u)$ is the variance of the values $T_iu$, and we have
\begin{equation}\label{eq:lv}
    L(u)^2=V(u)+\|u-Tu\|^2 .
\end{equation}
In a Hilbert space the existence of a common fixed point $p$ gives
\begin{equation}\label{eq:passage}
    L(u)^2\le2\langle u-p,u-Tu\rangle\le2\|u-p\|\,\|u-Tu\| .
\end{equation}
This passage from the average to the individual maps is known, with a square root and thus with the exponent $1/4$ in place of $1/2$, see \cite[Lemma 3.7 and Theorem 3.8]{Si2017}.
For related projection algorithms, corresponding thresholds of the order $\varepsilon^{-4}$ appear in \cite[Theorem 4.1 and Corollary 4.3]{KhKo2014}.
We ask whether the loss is real.

\subsection{Linear maps}
For a polynomial $P(z)=\sum_{j=0}^np_jz^j$ with complex coefficients let
$$
    \|P\|_2^2=\sum_{j=0}^n|p_j|^2,\qquad\|P\|_1=\frac1{2\pi}\int_{-\pi}^\pi|P(e^{i\theta})|\,d\theta .
$$
Let $\lm$ be the largest of the weights.

\begin{theorem}\label{thm:linear}
    Let $P$ be a polynomial of degree at most $n$.
    \begin{enumerate}
        \item[(a)] If $T_1,\dots,T_N$ are linear contractions of a Hilbert space, then for every $x$
        $$
            V(P(T)x)\le\|P\|_2^2\big(\|x\|^2-\|T^{n+1}x\|^2\big).
        $$
        \item[(b)] If $\lm\le1/2$, then there are surjective linear isometries $T_1,\dots,T_N$ of $\ell^2(\ZZ)$ without nonzero common fixed points such that for every $P\ne0$ some unit vector $x$ satisfies
        $$
            V(P(T)x)=\|P\|_2^2 .
        $$
        \item[(c)] If $\lm>1/2$ and the $T_i$ are linear isometries, then for every unit vector $x$
        $$
            V(P(T)x)\le\big(1-(2\lm-1)^{2n+2}\big)\|P\|_2^2 .
        $$
        On the other hand, for every $P\ne0$ there are surjective linear isometries $T_i$ and a unit vector $x$ with
        $$
            V(P(T)x)\ge\frac{\|P\|_2^2}{1+\eta},\qquad\eta=\frac{(2\lm-1)^2\|P\|_1^2}{4\lm(1-\lm)\|P\|_2^2}.
        $$
    \end{enumerate}
\end{theorem}

The spaces here are complex.
Proposition \ref{prop:gram} below determines the exact maxima of $V$ and $L^2$ for isometries, also when a weight exceeds $1/2$.
For real coefficients part (a) holds in real spaces with the same proof, and a complex space can be regarded as a real one.
For two maps with equal weights, the isometries in part (b) are the bilateral shift and the same shift with one sign changed, and they are defined on the real space $\ell^2(\ZZ)$.

\subsection{Krasnosel'ski\u{\i}--Mann iterates}
Let
$$
    \sigma_n^2=\sum_{k=1}^n\alpha_k(1-\alpha_k),
$$
and let $S_n$ and $S_n'$ be independent random variables, both distributed as the sum of $n$ independent Bernoulli variables with the parameters $\alpha_1,\dots,\alpha_n$.
Bernoulli sums are also the main tool in \cite{CoSoVa2014}.
We put
$$
    \beta_n=\PP(S_n=S_n') .
$$
For $\alpha_k=1/2$ we have $\sigma_n=\sqrt n/2$ and $\beta_n=4^{-n}\binom{2n}n$.

\begin{theorem}\label{thm:km}
    \begin{enumerate}
        \item[(a)] For linear isometries $T_i$ and unit starting vectors the supremum of $V(u_n)$ is $\beta_n$ if $\lm\le1/2$, and it is attained for all $n$ and all steps by the same maps.
        If $\lm>1/2$, then the supremum is less than $\beta_n$.
        \item[(b)] For $\sigma_n>0$ we have $\beta_n\le\sqrt\pi/(4\sigma_n)$.
        If $\sigma_n\to\infty$, then for all fixed weights the suprema of $V(u_n)$ and of $L(u_n)^2$ in \textup{(a)} are asymptotic to $1/(2\sqrt\pi\,\sigma_n)$.
        \item[(c)] For arbitrary nonexpansive maps $T_i$ with a common fixed point $p$,
        $$
            L(u_n)^2\le\frac{\|u_0-p\|^2}{\sigma_n}\qquad\text{if }\sigma_n>0 .
        $$
    \end{enumerate}
\end{theorem}

For $\alpha_k=1/2$ this says that the uniform rate of $L(u_n)$ for linear isometries is asymptotic to $(\pi n)^{-1/4}$, and for all nonexpansive maps with a common fixed point it is at most $\sqrt2\,n^{-1/4}$.
At a fixed horizon the linear bound for $V$ can fail for nonlinear maps, even with two equal weights.

\begin{proposition}\label{prop:nonlinear}
    There are nonexpansive maps $T_1,T_2$ of $\RR^3$ with $T_1(0)=T_2(0)=0$ and a unit vector $u_0$ such that for the weights $1/2$ and the steps $1/2$
    $$
        V(u_2)=\frac{3461}{9216}>\frac38=\beta_2 .
    $$
\end{proposition}

\subsection{Fixed starting points and better methods}
The maximizing starting point in Theorem \ref{thm:km} may depend on $n$.
For a fixed starting point the individual residuals are much smaller for most $n$.

\begin{theorem}\label{thm:fixed}
    Let $T_i$ be nonexpansive maps with a common fixed point $p$.
    \begin{enumerate}
        \item[(a)] We have
        $$
            \sum_{k=1}^\infty\alpha_k(1-\alpha_k)L(u_{k-1})^2\le\|u_0-p\|^2 .
        $$
        In particular $\min_{0\le k<n}L(u_k)\le\|u_0-p\|/\sigma_n$ if $\sigma_n>0$.
        If $\sigma_n\to\infty$, then $\sqrt{\sigma_n}\,L(u_n)\to0$.
        \item[(b)] Let $\lm\le1/2$, let $T_i$ be the isometries from Theorem \ref{thm:linear}\textup{(b)}, and let all $\alpha_k$ be equal to $\alpha\in(0,1)$.
        For every sequence $\varepsilon_n\to0$ there is a starting point with $L(u_n)\ge\varepsilon_nn^{-1/4}$ for infinitely many $n$.
    \end{enumerate}
\end{theorem}

For a constant step in $(0,1)$, the best of the first $n$ iterates therefore has individual residuals of the order $n^{-1/2}$, while the last one has only the order $n^{-1/4}$ in the worst case.
Similar differences between the last iterate and the best or averaged iterates are known for the objective errors of splitting schemes \cite{DaYi2016} and for the duality gap in saddle point problems \cite{GoPaDaOz2020}.

The points produced by a method which evaluates only the average $T$ usually lie in the spaces
$$
    K_n(x)=x+\Span\{(I-T)T^jx:0\le j<n\}
$$
if $T$ is linear.
The iterates \eqref{eq:km} and the Halpern iterates
\begin{equation}\label{eq:halpern}
    u_k=\frac1{k+1}u_0+\frac k{k+1}Tu_{k-1}\qquad(k\ge1)
\end{equation}
satisfy $u_n\in K_n(u_0)$, and the coefficients may also depend on the results of previous evaluations.

\begin{theorem}\label{thm:methods}
    \begin{enumerate}
        \item[(a)] Let $\lm\le1/2$ and let $T_i$ be the isometries from Theorem \ref{thm:linear}\textup{(b)}.
        For every $n\ge0$ there is a unit vector $x$ with $V(y)\ge1/(n+1)$ for all $y\in K_n(x)$.
        For any fixed weights and each $n$ there are linear isometries and a unit vector $x$ such that, uniformly for $y\in K_n(x)$,
        $$
            V(y)\ge\frac{1-o(1)}{n+1}\qquad(n\to\infty).
        $$
        \item[(b)] The Halpern iterates satisfy $L(u_n)^2\le4\|u_0-p\|^2/(n+1)$ for all nonexpansive maps $T_i$ with a common fixed point $p$, and $V(u_n)\le\|u_0\|^2/(n+1)$ if the $T_i$ are linear contractions.
    \end{enumerate}
\end{theorem}

Thus the order $n^{-1/2}$ of $L$ is optimal in this class.
For linear maps the Halpern iteration is minimax for $V$ when $\lm\le1/2$, and asymptotically minimax for every fixed choice of weights.
The bound for the residual of $T$ used in (b) is due to Lieder \cite{Li2021}, and the exact complexity for this residual was determined by Park and Ryu \cite{PaRy2022}.

\subsection{Resolvents and proximal maps}
A map $J$ is \emph{firmly nonexpansive} if $2J-I$ is nonexpansive.
These maps are the resolvents $J=(I+A)^{-1}$ of maximal monotone operators $A$, and the fixed points of $J$ are the zeros of $A$ \cite[Chapter 23]{BaCo2017}.
If $A$ is the subdifferential of a proper lower semicontinuous convex function $f$, then $J=\prox_f$.
In particular, metric projections onto closed convex sets are proximal maps.
We consider the parallel iteration
\begin{equation}\label{eq:parallel}
    u_k=\sum_{i=1}^N\la_iJ_iu_{k-1}\qquad(k\ge1).
\end{equation}

\begin{theorem}\label{thm:resolvents}
    Let $J_1,\dots,J_N$ be firmly nonexpansive maps with a common fixed point $p$, let $R=\|u_0-p\|$ and $n\ge1$.
    \begin{enumerate}
        \item[(a)] We have
        $$
            \sum_{i=1}^N\la_i\|J_iu_n-u_n\|^2\le\frac{R^2}{2\sqrt n}.
        $$
        The order $n^{-1/2}$ is sharp.
        If $\lm\le1/2$, then there are fixed linear maps $J_i$ for which the left side can be at least $\frac14 4^{-n}\binom{2n}nR^2$ for every $n$, with a starting point depending on $n$.
        \item[(b)] If $J_i=\prox_{f_i}$, then
        $$
            \sum_{i=1}^N\la_i\|J_iu_n-u_n\|^2\le\frac{R^2}{2n+1}.
        $$
        The order $n^{-1}$ is sharp already for the projections onto two lines in the plane and the weights $1/2$.
    \end{enumerate}
\end{theorem}

In particular the slower worst-case rate for general resolvents cannot be attained by proximal maps.

\section{Linear maps}\label{sec:linear}

We use two elementary identities.
If the vectors $y_i$ have the weighted mean $y=\sum\la_iy_i$, then
\begin{equation}\label{eq:variance}
    \sum_{i=1}^N\la_i\|y_i-z\|^2=\sum_{i=1}^N\la_i\|y_i-y\|^2+\|y-z\|^2
\end{equation}
for all $z$.
This gives \eqref{eq:lv}.
With $z=0$ and $y_i=T_iu$ we obtain for linear contractions
\begin{equation}\label{eq:defect}
    V(u)\le\|u\|^2-\|Tu\|^2,
\end{equation}
with equality for linear isometries.

\begin{proof}[Proof of Theorem \ref{thm:linear}(a)]
    The operator $D=(I-T^*T)^{1/2}$ satisfies $\|Du\|^2=\|u\|^2-\|Tu\|^2$.
    By \eqref{eq:defect} and the Cauchy--Schwarz inequality
    $$
        V(P(T)x)\le\Big\|\sum_{j=0}^np_jDT^jx\Big\|^2\le\|P\|_2^2\sum_{j=0}^n\|DT^jx\|^2 .
    $$
    The last sum telescopes to $\|x\|^2-\|T^{n+1}x\|^2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:linear}(b)]
    The largest of the numbers $\la_i$ is at most the sum of the others, so they are the lengths of the sides of a closed polygon in the plane, possibly degenerate.
    Hence there are complex numbers $\omega_i$ of modulus one with $\sum\la_i\omega_i=0$.
    Let $e_j$, $j\in\ZZ$, be the standard basis of $\ell^2(\ZZ)$ and define
    $$
        T_ie_j=e_{j-1}\quad(j\ne0),\qquad T_ie_0=\omega_ie_{-1} .
    $$
    These are surjective isometries.
    If $T_ix=x$ for all $i$, then the coordinates of $x$ satisfy $x_{j-1}=x_j$ for $j\ne0$.
    So they are constant for $j\ge0$ and for $j\le-1$, and $x=0$.
    The average $T$ maps $e_0$ to $0$ and $e_j$ to $e_{j-1}$ for $j\ne0$.
    Since $T_iy-Ty=\omega_iy_0e_{-1}$, we have
    \begin{equation}\label{eq:coordinate}
        V(y)=|y_0|^2\qquad(y\in\ell^2(\ZZ)).
    \end{equation}
    If $x$ is supported on $j\ge0$, then $(T^jx)_0=x_j$ and
    \begin{equation}\label{eq:pairing}
        (P(T)x)_0=\sum_{j=0}^np_jx_j .
    \end{equation}
    For the unit vector $x=\|P\|_2^{-1}\sum_j\overline{p_j}e_j$ this is equal to $\|P\|_2$.
\end{proof}

Before proving part (c), we give a finite-dimensional formula for arbitrary weights.
As in the performance estimation approach of \cite{DrTe2014}, one optimizes over a Gram matrix.
Here a single pair of matrix inequalities describes the possible orbits, independently of the number of maps.

\begin{proposition}\label{prop:gram}
    Put $c=\max(0,2\lm-1)$ and let $G$ range over positive semidefinite Hermitian matrices indexed by $0,\dots,n+1$.
    Write
    $$
        G_-=(G_{ij})_{i,j=0}^n,\qquad
        G_+=(G_{i+1,j+1})_{i,j=0}^n,\qquad
        H=(G_{i,j+1})_{i,j=0}^n .
    $$
    For linear isometries $T_i$ on complex Hilbert spaces of arbitrary dimension and unit vectors $x$, the possible pairs
    $(V(P(T)x),L(P(T)x)^2)$ are exactly
    $$
        p^*(G_--G_+)p,\qquad p^*(2G_--H-H^*)p ,
    $$
    where $p=(p_0,\dots,p_n)^{\mathsf T}$ and
    $$
        G_{00}=1,\qquad c^2G_-\preceq G_+\preceq G_- .
    $$
    Both maxima are attained by unitary matrices of size at most $n+2$.
\end{proposition}
\begin{proof}
    The triangle inequality and its reverse give $c\|y\|\le\|Ty\|\le\|y\|$.
    Take $G$ to be the Gram matrix of $x,Tx,\dots,T^{n+1}x$, with inner products linear in the second variable.
    Applying the bounds to linear combinations of the first $n+1$ vectors gives the matrix inequalities.
    The two expressions follow from \eqref{eq:defect} with equality and \eqref{eq:lv}.

    Conversely, take vectors $v_0,\dots,v_{n+1}$ with Gram matrix $G$ and let $E$ be their span.
    On the span $D$ of the first $n+1$ vectors the rule $Av_j=v_{j+1}$ is well defined by $G_+\preceq G_-$.
    All singular values of $A\colon D\to E$ lie in $[c,1]$.
    Take an orthonormal basis $e_j$ of $D$ and an orthonormal family $f_j$ of $E$ with $Ae_j=s_jf_j$, completing the family also for the zero singular values.
    Extend both families to bases of $E$.

    For each $s\in[c,1]$ there are phases $\omega_i$ with $\sum_i\la_i\omega_i=s$.
    Indeed the lengths $\la_1,\dots,\la_N,s$ form a closed polygon, possibly degenerate, since no length exceeds the sum of the others.
    Apply this to each $s_j$ and set $T_ie_j=\omega_{ij}f_j$, using phase one on the added basis vectors.
    These unitaries have average $A$ on $D$, so $T^jv_0=v_j$ for $0\le j\le n+1$.
    Finally, the constraints give $G_{jj}\le1$ for every $j$, whence the feasible set is compact.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:linear}(c)]
    Let $\la=\lm$ and $c=2\la-1\in(0,1)$.
    For isometries $T_i$ we have $\|Tx\|\ge\la\|x\|-(1-\la)\|x\|=c\|x\|$.
    So $\|T^{n+1}x\|\ge c^{n+1}\|x\|$, and the upper bound follows from (a).

    For the lower bound put $\kappa=1-c^2=4\la(1-\la)$ and $Q=P/\|P\|_2$, so $\eta=c^2\|Q\|_1^2/\kappa$.
    Let $\mu$ be the measure on $[-\pi,\pi]$ with the density
    $$
        m(\theta)=\frac{\eta\,|Q(e^{i\theta})|}{2\pi\|Q\|_1} .
    $$
    It has the total mass $\eta$.
    On $\ell^2(\{0,1,\dots\})\oplus L^2(\mu)$ consider the contraction $W=S\oplus M$, where $S$ is the backward shift and $M$ is the multiplication by $e^{i\theta}$.
    Let
    $$
        x=\big((\overline{q_0},\dots,\overline{q_n},0,0,\dots),1\big),\qquad Q(z)=\sum_{j=0}^nq_jz^j ,
    $$
    let $E$ be the closed span of the vectors $W^jx$, $j\ge0$, and let $A$ be the restriction of $W$ to the invariant subspace $E$.

    We claim that $\|Ay\|\ge c\|y\|$ for $y\in E$.
    It suffices to consider $y=B(W)x$ for a polynomial $B(z)=\sum b_jz^j$.
    The coordinate of $y$ with the index $0$ is
    $$
        y_0=\sum_{j=0}^nb_j\overline{q_j}=\frac1{2\pi}\int_{-\pi}^\pi B(e^{i\theta})\overline{Q(e^{i\theta})}\,d\theta .
    $$
    The second component of $y$ is the function $B(e^{i\theta})$, so by the Cauchy--Schwarz inequality
    $$
        |y_0|^2\le
        \int |B|^2\,d\mu\cdot\frac1{4\pi^2}\int_{-\pi}^\pi
        \frac{|Q(e^{i\theta})|^2}{m(\theta)}\,d\theta
        =\frac{\kappa}{c^2}\int |B|^2\,d\mu ,
    $$
    with the quotient set to zero at the finitely many zeros of $Q$ on the circle.
    Since $\|y\|^2\ge |y_0|^2+\int |B|^2\,d\mu$, this gives
    $$
        |y_0|^2=(c^2+\kappa)|y_0|^2\le\kappa\|y\|^2 .
    $$
    Now $\|Ay\|^2=\|y\|^2-|y_0|^2$, proving the claim.

    Write $\widehat x=x/\sqrt{1+\eta}$, a unit vector.
    The Gram matrix of $\widehat x,A\widehat x,\dots,A^{n+1}\widehat x$ satisfies the constraints of Proposition \ref{prop:gram}.
    Use the unitaries and initial vector $v_0$ it supplies.
    For every polynomial $B$ of degree at most $n$, the defect identity gives
    \begin{equation}\label{eq:tilt}
        V(B(T)v_0)=\|B(A)\widehat x\|^2-\|AB(A)\widehat x\|^2
        =\frac1{1+\eta}\Big|\sum_{j=0}^n b_j\overline{q_j}\Big|^2 .
    \end{equation}
    Taking $B=P$ proves the lower bound.
\end{proof}

\section{Krasnosel'ski\u{\i}--Mann iterates}\label{sec:km}

For linear $T$ we have $u_n=P_n(T)u_0$ with
\begin{equation}\label{eq:product}
    P_n(z)=\prod_{k=1}^n(1-\alpha_k+\alpha_kz)=\sum_{j=0}^n\PP(S_n=j)z^j .
\end{equation}
Hence $\|P_n\|_2^2=\sum_j\PP(S_n=j)^2=\beta_n$, and Theorem \ref{thm:km}(a) follows from Theorem \ref{thm:linear}.

\begin{proof}[Proof of Theorem \ref{thm:km}(b)]
    We have $|1-\alpha+\alpha e^{i\theta}|^2=1-4\alpha(1-\alpha)\sin^2(\theta/2)$.
    By Parseval's identity
    $$
        \beta_n=\frac1{2\pi}\int_{-\pi}^\pi\prod_{k=1}^n\big(1-4\alpha_k(1-\alpha_k)\sin^2(\theta/2)\big)\,d\theta .
    $$
    The inequalities $1-s\le e^{-s}$ and $\sin^2(\theta/2)\ge\theta^2/\pi^2$ for $|\theta|\le\pi$ show that the product is at most $\exp(-4\sigma_n^2\theta^2/\pi^2)$.
    Integration over the real line gives $\beta_n\le\sqrt\pi/(4\sigma_n)$.
    Let $\sigma_n\to\infty$ and substitute $\theta=t/\sigma_n$.
    For fixed $t$ the logarithm of the product is
    $$
        -4\sigma_n^2\sin^2\Big(\frac t{2\sigma_n}\Big)+O\Big(\sigma_n^2\cdot\frac{t^4}{\sigma_n^4}\Big)\to-t^2 .
    $$
    By dominated convergence
    $$
        \sigma_n\beta_n\to\frac1{2\pi}\int_{-\infty}^\infty e^{-t^2}\,dt=\frac1{2\sqrt\pi} .
    $$

    For $\lm\le1/2$ this describes the supremum of $V(u_n)$.
    Let $\lm>1/2$.
    The estimate of the product also gives
    $$
        \|P_n\|_1\le\frac1{2\pi}\int_{-\infty}^\infty\exp\Big(-\frac{2\sigma_n^2\theta^2}{\pi^2}\Big)\,d\theta=O(\sigma_n^{-1}) ,
    $$
    so the number $\eta$ in Theorem \ref{thm:linear}(c) is $O(\sigma_n^{-1})$, and the supremum of $V(u_n)$ is again asymptotic to $\beta_n$.
    Finally, $\|u_n-Tu_n\|\le\sigma_n^{-1}$ by \eqref{eq:energy} below, and \eqref{eq:lv} shows that the supremum of $L(u_n)^2$ has the same asymptotics.
\end{proof}

Now let $T_i$ be arbitrary nonexpansive maps with the common fixed point $p$.
From
$$
    \|T_iu-u\|^2=\|T_iu-p\|^2+\|u-p\|^2-2\langle T_iu-p,u-p\rangle\le2\langle u-p,u-T_iu\rangle
$$
we get \eqref{eq:passage}.
The identity $\|(1-\alpha)a+\alpha b\|^2+\alpha(1-\alpha)\|a-b\|^2=(1-\alpha)\|a\|^2+\alpha\|b\|^2$ for $a=u-p$ and $b=T_iu-p$ gives, after averaging over $i$ and using the convexity of the square of the norm,
\begin{equation}\label{eq:step}
    \|(1-\alpha)u+\alpha Tu-p\|^2+\alpha(1-\alpha)L(u)^2\le\|u-p\|^2 .
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:km}(c)]
    Put $\rho_k=\|u_k-Tu_k\|$.
    We have $u_{k-1}-u_k=\alpha_k(u_{k-1}-Tu_{k-1})$ and
    $$
        \rho_k\le(1-\alpha_k)\rho_{k-1}+\|Tu_{k-1}-Tu_k\|\le\rho_{k-1} .
    $$
    Since $\rho_k\le L(u_k)$ by \eqref{eq:lv}, summation of \eqref{eq:step} yields
    \begin{equation}\label{eq:energy}
        \|u_n-p\|^2+\sigma_n^2\rho_n^2\le\|u_0-p\|^2 .
    \end{equation}
    By \eqref{eq:passage}
    $$
        \sigma_nL(u_n)^2\le2\|u_n-p\|\cdot\sigma_n\rho_n\le\|u_n-p\|^2+\sigma_n^2\rho_n^2\le\|u_0-p\|^2 .
    $$
    This is the assertion.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:nonlinear}]
    Consider the following vectors, where $u_1$ and $u_2$ are obtained from \eqref{eq:km}.
    $$
        \begin{array}{c|ccc}
            k&u_k&T_1u_k&T_2u_k\\\hline
            0&(48,0,0)&(32,34,-11)&(32,22,28)\\
            1&(40,14,\frac{17}4)&(18,33,-18)&(18,16,34)\\
            2&(29,\frac{77}4,\frac{49}8)&(12,24,-23)&(11,6,33)
        \end{array}
    $$
    Put $T_1(0)=T_2(0)=0$.
    One checks that $\|T_iv-T_iv'\|\le\|v-v'\|$ for all $v,v'\in\{0,u_0,u_1,u_2\}$, which are twelve inequalities between rational numbers.
    By Kirszbraun's theorem the maps extend to nonexpansive maps of $\RR^3$.
    We have
    $$
        V(u_2)=\tfrac14\|T_1u_2-T_2u_2\|^2=\tfrac14(1+18^2+56^2)=\tfrac{3461}4 ,
    $$
    and rescaling the maps to $z\mapsto T_i(48z)/48$ gives the claim with a unit starting point.
\end{proof}

\begin{remark}
    The example separates the two classes for $V$ at $n=2$.
    It leaves open whether the sharp asymptotic constants agree.
\end{remark}

\section{Fixed starting points and better methods}\label{sec:fixed}

\begin{proof}[Proof of Theorem \ref{thm:fixed}]
    (a) The first inequality is the sum of \eqref{eq:step}, and the second one follows immediately.
    Let $\sigma_n\to\infty$.
    Since the numbers $\rho_k=\|u_k-Tu_k\|\le L(u_k)$ do not increase, for $m<n$
    $$
        (\sigma_n^2-\sigma_m^2)\rho_n^2\le\sum_{k=m+1}^n\alpha_k(1-\alpha_k)\rho_{k-1}^2 .
    $$
    The right side is bounded by the tail of a convergent series.
    Letting first $n\to\infty$ and then $m\to\infty$ we get $\sigma_n\rho_n\to0$.
    Now \eqref{eq:passage} implies $\sigma_nL(u_n)^2\le2\|u_0-p\|\sigma_n\rho_n\to0$.

    (b) For constant steps let $v_n=\beta_n^{-1/2}\sum_j\PP(S_n=j)e_j$.
    This is a unit vector with nonnegative coordinates and $(P_n(T)v_n)_0=\sqrt{\beta_n}$ by \eqref{eq:pairing}.
    By Theorem \ref{thm:km}(b) there is $c>0$ with $\sqrt{\beta_n}\ge cn^{-1/4}$ for $n\ge1$.
    Choose $n_1<n_2<\dots$ with $|\varepsilon_{n_k}|\le c2^{-k}$ and let $u_0=\sum_k2^{-k}v_{n_k}$.
    All coordinates are nonnegative, so \eqref{eq:coordinate} and \eqref{eq:pairing} give
    $$
        L(u_{n_k})\ge\sqrt{V(u_{n_k})}=(P_{n_k}(T)u_0)_0\ge2^{-k}\sqrt{\beta_{n_k}}\ge\varepsilon_{n_k}n_k^{-1/4}
    $$
    for all $k$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:methods}]
    (a) Let $x=(n+1)^{-1/2}(e_0+\dots+e_n)$.
    For $j<n$ the coordinate of $(I-T)T^jx$ with the index $0$ is $x_j-x_{j+1}=0$.
    So $y_0=x_0=(n+1)^{-1/2}$ for all $y\in K_n(x)$, and \eqref{eq:coordinate} gives $V(y)=1/(n+1)$.

    If $\lm>1/2$, take $P(z)=1+z+\dots+z^n$ in \eqref{eq:tilt}.
    Then $q_j=1/\sqrt{n+1}$ and
    $$
        \|P\|_1=O(\log(n+2)),\qquad \eta=O\left(\frac{\log^2(n+2)}{n+1}\right).
    $$
    Indeed $|P(e^{i\theta})|\le\min(n+1,\pi/|\theta|)$ for $0<|\theta|\le\pi$ by the geometric sum.
    Every $y\in K_n(v_0)$ has the form $B(T)v_0$ with $\deg B\le n$ and $B(1)=1$.
    Hence $V(y)=1/((1+\eta)(n+1))$ throughout this affine space.

    (b) By \cite[Theorem 2.1]{Li2021} the iterates \eqref{eq:halpern} satisfy $\|u_n-Tu_n\|\le2\|u_0-p\|/(n+1)$.
    By induction $\|u_n-p\|\le\|u_0-p\|$, and \eqref{eq:passage} gives the first bound.
    If $T$ is linear, then $(n+1)u_n=u_0+nTu_{n-1}$, and hence
    $$
        u_n=\frac1{n+1}\sum_{j=0}^nT^ju_0 .
    $$
    The sum of the squares of the coefficients is $1/(n+1)$, and Theorem \ref{thm:linear}(a) completes the proof.
\end{proof}

\section{Resolvents and proximal maps}\label{sec:resolvents}

\begin{proof}[Proof of Theorem \ref{thm:resolvents}]
    (a) The maps $T_i=2J_i-I$ are nonexpansive and have the same fixed points as $J_i$.
    The iteration \eqref{eq:parallel} is \eqref{eq:km} with $\alpha_k=1/2$, and
    $$
        \sum_{i=1}^N\la_i\|J_iu-u\|^2=\tfrac14L(u)^2 .
    $$
    Theorem \ref{thm:km}(c) with $\sigma_n=\sqrt n/2$ gives the upper bound.
    For the lower bound we take $J_i=\frac12(I+T_i)$ with the isometries from Theorem \ref{thm:linear}(b) and use $L(u_n)^2\ge V(u_n)$.

    (b) Consider the Moreau envelopes
    $$
        g_i(u)=\min_z\Big(f_i(z)+\frac12\|z-u\|^2\Big) .
    $$
    They are convex and differentiable, the gradient $\nabla g_i=I-J_i$ is nonexpansive, and $g_i$ has the same infimum as $f_i$ \cite[Chapter 12]{BaCo2017}.
    The infimum is attained at the fixed points of $J_i$.
    Let $g=\sum\la_ig_i$.
    Then \eqref{eq:parallel} is the gradient method $u_k=u_{k-1}-\nabla g(u_{k-1})$ for a convex function whose gradient has the Lipschitz constant $1$ and whose minimum is attained at $p$.
    By \cite[Theorem 3.1]{DrTe2014}
    $$
        g(u_n)-g(p)\le\frac{R^2}{4n+2} .
    $$
    This theorem is stated for finite-dimensional spaces, and we apply it to the restriction of $g$ to the finite-dimensional affine subspace spanned by $p$, $u_0,\dots,u_n$ and the translates of $p$ by the gradients at these points.
    On the other hand,
    $$
        g_i(u)=f_i(J_iu)+\tfrac12\|J_iu-u\|^2\ge g_i(p)+\tfrac12\|J_iu-u\|^2 .
    $$
    Averaging over $i$ we get the upper bound.

    For the sharpness let $J_1$ and $J_2$ be the projections onto two lines through $0$ in the plane which form the angle $2\varphi\in(0,\pi/2)$.
    A unit vector $u_0$ on the bisector is an eigenvector of $\frac12(J_1+J_2)$ with the eigenvalue $\mu=\cos^2\varphi$.
    The square of its distance from both lines is $\sin^2\varphi=1-\mu$, and therefore
    $$
        \tfrac12\|J_1u_n-u_n\|^2+\tfrac12\|J_2u_n-u_n\|^2=\mu^{2n}(1-\mu) .
    $$
    For $\mu=2n/(2n+1)$ this is at least $e^{-1}/(2n+1)$.
\end{proof}

\begin{remark}
    One pair of projections in a separable Hilbert space gives this lower bound for all $n$, with a starting point depending on $n$.
    It suffices to take the direct sum of planes with the angles used above.
\end{remark}

\section{Programs and questions}\label{sec:remarks}

The directory \texttt{anc} includes the version files for Lean and the two programs below.
The file \texttt{E001Residuals.lean} is a formalization in Lean 4 with Mathlib.
It contains the upper bound in Theorem \ref{thm:linear}(a) for real spaces, together with \eqref{eq:defect} for vectors of bounded norm, the inequality \eqref{eq:step}, and Theorem \ref{thm:km}(c) for $p=0$.
It also checks the scalar inequality for the auxiliary measure and the rational data in Proposition \ref{prop:nonlinear}, including both iterations and all distance inequalities.
The operator constructions, the extension of the two finite maps, the asymptotic formulas and the results from Sections \ref{sec:fixed} and \ref{sec:resolvents} are not formalized.
The program \texttt{check\_e001.py} tests the Gram matrix formulas, the two shifts, the table in the proof of Proposition \ref{prop:nonlinear} and the example with projections in exact arithmetic.
The proofs do not depend on the program.

\begin{enumerate}
    \item For fixed weights, steps with $\sigma_n\to\infty$ and $\|u_0-p\|=1$, what is the supremum of $V(u_n)$ for nonexpansive maps with common fixed point $p$?
    By Theorem \ref{thm:km} the ratio to $\beta_n$ has lower limit at least $1$ and upper limit at most $2\sqrt\pi$.
    Does it converge?
    \item Theorem \ref{thm:methods} concerns methods which evaluate the average $T$.
    Can a method with separate access to $T_1,\dots,T_N$ and $n$ evaluations of each map have a better order than $n^{-1/2}$?
    \item What is the sharp order of $L(u_n)$ in uniformly convex Banach spaces?
\end{enumerate}


\begin{thebibliography}{99}
    \raggedright
    \bibitem{BaCo2017} H. H. Bauschke and P. L. Combettes, {\it Convex Analysis and Monotone Operator Theory in Hilbert Spaces}, 2nd ed., Springer, Cham, 2017.
    \bibitem{CoSoVa2014} R. Cominetti, J. A. Soto and J. Vaisman, {\it On the rate of convergence of Krasnosel'ski\u{\i}--Mann iterations and their connection with sums of Bernoullis}, Israel J. Math. {\bf 199} (2014), no. 2, 757--772.
    \bibitem{DaYi2016} D. Davis and W. Yin, {\it Convergence rate analysis of several splitting schemes}, in: Splitting Methods in Communication, Imaging, Science, and Engineering, Springer, Cham, 2016, 115--163.
    \bibitem{DrTe2014} Y. Drori and M. Teboulle, {\it Performance of first-order methods for smooth convex minimization: a novel approach}, Math. Program. {\bf 145} (2014), no. 1--2, 451--482.
    \bibitem{GoPaDaOz2020} N. Golowich, S. Pattathil, C. Daskalakis and A. Ozdaglar, {\it Last iterate is slower than averaged iterate in smooth convex-concave saddle point problems}, Proc. Mach. Learn. Res. {\bf 125} (2020), 1758--1784.
    \bibitem{KhKo2014} M. A. A. Khan and U. Kohlenbach, {\it Quantitative image recovery theorems}, Nonlinear Anal. {\bf 106} (2014), 138--150. We use the numbering of the authors' version of April 11, 2014.
    \bibitem{Li2021} F. Lieder, {\it On the convergence rate of the Halpern-iteration}, Optim. Lett. {\bf 15} (2021), no. 2, 405--418.
    \bibitem{PaRy2022} J. Park and E. K. Ryu, {\it Exact optimal accelerated complexity for fixed-point iterations}, Proc. Mach. Learn. Res. {\bf 162} (2022), 17420--17457.
    \bibitem{Si2017} A. Sipo\c{s}, {\it Effective results on a fixed point algorithm for families of nonlinear mappings}, Ann. Pure Appl. Logic {\bf 168} (2017), no. 1, 112--128. We use the numbering of arXiv:1606.03895v2.
\end{thebibliography}
\end{document}